\documentclass[12pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{mathrsfs}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Yablo's paradox and the choice of Heisenberg cut},
  pdfauthor={Zhenyu Sun}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb{N}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv: #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}: \nolinkurl{#1}}}

\title{Yablo's paradox and the choice of Heisenberg cut}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
In a fixed quantum circuit, a cut selects which binary records to read
projectively. If each pair has zero probability of two ones in some cut
containing it, all cuts share a unique law supported on sequences with
at most one nonzero entry.

Yablo's $i$th equation says that record $i$ is one exactly when all later
records are zero. Let $d_i$ be its failure probability on reading this
suffix, including $i$. Under pairwise exclusion the possible errors
are precisely the nondecreasing sequences in $[0,1]$ tending to one.
Without that hypothesis the only condition on $(d_i)$ in $[0,1]$ is
$\sum_i d_i=\infty$.

On a transitive forward graph all equations can be certain in their own
cuts exactly when each nonsink points to a sink. We construct an acyclic
dependency graph with no Boolean solution although each equation holds
almost surely in its own commuting cut. Every possible finite commuting
outcome extends to a valuation possible on every finite cut, yet nine
records rule out a common law.
\end{abstract}

{\small\linespread{0.89}\selectfont\tableofcontents}

\section{Introduction}\label{intro}

In Yablo's sequence each statement says that all later statements are
false \cite{Yablo}. Truncate the sequence after $n$ terms and impose the
same rule at every remaining position. The last statement is true by
the empty conjunction, so all the others are false. As $n$ increases, these
unique assignments converge at every fixed coordinate to zero. The limit violates
\emph{every} equation of the infinite sequence. Indeed, with
$\N=\{1,2,\ldots\}$ and $a_i=1$ denoting truth, the equations are
\begin{equation}\label{Y}
 a_i=1 \quad\Longleftrightarrow\quad
 a_j=0\ \text{for every }j>i .
\end{equation}
The last true statement has disappeared. Nor can any term be true in a
solution, since it would leave a zero tail and falsify the next equation.

Nurgalieva and Vilasini \cite[\S5.1]{NV} conjecture that causal physical
theories preclude Yablo-type paradoxes for an infinite acyclic reference
graph. Their motivating case \cite[Eq.~(9)]{NV} is exactly \eqref{Y},
with $a_i$ the outcome of a new observer added at time $i$ without
changing the preceding experiment. They leave the infinite setting
open. We study this case in a fixed quantum circuit and then vary the
set of successors in each equation.

An additional choice now enters. A laboratory may be treated coherently,
or its record may be read. For example, the statement that $a_i$ and $a_j$
cannot both be one can be tested by reading just those two records. The
statement that a zero at $i$ must be followed by a one calls for a search
through the entire suffix. The two experiments use different Heisenberg
cuts.

The distinction matters even for a single qubit. Prepare
$|+\rangle=(|0\rangle+|1\rangle)/\sqrt{2}$ and test for $|+\rangle$.
The test succeeds with certainty. Insert a computational basis measurement
before the test and sum over its outcomes. Each branch now contributes
$1/4$, so the success probability falls to $1/2$. Forgetting the result
leaves the disturbance in place. Causality allows one to discard the
\emph{last} measurement. To obtain a common law for all cuts one must also
justify deletion in the middle of a sequence
\cite[\S4.3]{Milz}.

For the forward implication of \eqref{Y}, the relevant probabilities are
zeros. If a sum of branch probabilities vanishes, every branch vector in
that sum vanishes. We can then add the vectors themselves and remove the
intervening measurements. Applied to every pair, this observation determines
the whole law. If $p_i$ is the probability of one when only $i$ is read,
then $\sum_i p_i\leq 1$ and
\[
 \Pr(\text{all records from }i\text{ onwards are zero})=1-\sum_{j\geq i}p_j
 \longrightarrow 1 .
\]
Thus the forward implications force the failure probabilities of the
reverse implications to approach one (Theorem~\ref{main}).

Now allow both implications to fail and measure the error of each equation
in its own suffix. The errors must have divergent sum, and this is the
only restriction (Theorem~\ref{rates}). For example, the errors can be
$1/(i+1)$ but cannot be bounded by $1/(i+1)^2$. The proof compares the all-zero
branches of two adjacent suffixes. A related comparison with a more distant
suffix gives a constraint on the two-record experiments whenever the
suffix errors tend to zero.

Choosing a subset of later records at each site gives a directed graph.
Theorem~\ref{trans} classifies transitive graphs. Theorem~\ref{example}
gives an acyclic graph whose equations are individually certain in their
own cuts and jointly inconsistent. The example separates extension of
possible outcomes from extension of their probabilities \cite{AB}. A
third issue arises for infinite rows. A pattern possible at every finite
stage can have probability zero in the limit.

We call an implication certain when its violation has probability zero,
even if its antecedent is null. An observed outcome or a conditioning
event must have positive probability. The existential clause in
\eqref{Y} allows a countable disjunction. A witness must occur at a
finite index, with no fixed deadline.

Our criterion for a contradiction is that no single assignment of values
to records satisfies all the equations once the cut labels are dropped.
Theorem~\ref{main} rules out even the probabilistic premises of
\cite[Eq.~(9)]{NV} in our model. Theorem~\ref{example} concerns this
assignment criterion on a different graph. The multi-agent question
also asks how one observer could derive a contradiction using the rules
for knowledge, compatibility and trust \cite[Defs.~10--13]{NV}. Our
edges specify which records occur in each equation. The full graph of
inferences available to observers may have additional edges, including
reverse ones. Our results leave the general multi-agent conjecture open.

\section{A common law from pairwise exclusion}\label{cuts}

\subsection{Finite cuts and infinite searches}

Fix a circuit and its input. At time $i$ a unitary update writes a binary
pointer in a memory. Following the setting choice in the augmented circuit
of Vilasini and Woods \cite[Def.~III.7 of the preprint]{VW}, we either
read the pointer or leave the laboratory coherent. Here a read is a
binary L\"uders measurement of the pointer alone. Subsequent operations may act on
the memory and even undo the update. They are fixed independently of the
cut. In particular, the external label retained when computing a branch
probability is never fed back into the circuit.

Purify the input and include any environments needed to implement fixed
channels. Write $\psi$ for the resulting unit vector, $U_{1:i}$ for the
unitary evolution through time $i$ with all readouts omitted, and $\Pi_i$
for the pointer projection onto one at that time. Set
\[
 P_i=U_{1:i}^{*}\Pi_i U_{1:i},\qquad Q_i=I-P_i,\qquad
 P_i^{[1]}=P_i,\quad P_i^{[0]}=Q_i .
\]
For a finite cut $F=\{i_1<\cdots<i_m\}$, let $\mu_F$ be the law obtained by
reading exactly the records in $F$. Moving the intervening unitaries to the
left of the branch product gives
\begin{equation}\label{history}
 \mu_F(x)=\norm{P_{i_m}^{[x_{i_m}]}\cdots P_{i_1}^{[x_{i_1}]}\psi}^{2},
 \qquad x\in\{0,1\}^F .
\end{equation}
We use this formula as our model. The projections need not commute.
For a calculation through time $n$ it suffices to have a common dilation
for the cuts through $n$, with earlier probabilities unchanged as $n$ grows.

An infinite cut $C\subseteq\N$ specifies one experiment. The laws on
$C\cap[1,n]$ are consistent as $n$ grows, since summing out the final
read uses only $\norm{P_i w}^2+\norm{Q_i w}^2=\norm{w}^2$. They therefore
define a probability measure $\mu_C$ on the binary sequences indexed by
$C$. This construction gives no consistency assertion between different
infinite cuts.

Write $W_F=Q_{i_m}\cdots Q_{i_1}$, with $W_\varnothing=I$, and
$e(F)=\mu_F(0)=\norm{W_F\psi}^2$. For an infinite cut put
\[
 e(C)=\mu_C(0)=\lim_{n\to\infty}e(C\cap[1,n]).
\]
Here and below $0$ denotes the all-zero pattern on the indicated set.
For a suffix we abbreviate
\begin{equation}\label{tail}
 e_{i,n}=e([i,n]),\qquad e_i=e([i,\infty))=\lim_{n\to\infty}e_{i,n}.
\end{equation}
The event complementary to this all-zero event is the increasing union
of the events that a one has appeared by time $n$. In a common Hilbert
space its effect is the strong limit of
\[
 \sum_{k=i}^{n} W_{[i,k-1]}^*P_k W_{[i,k-1]}
      = I-W_{[i,n]}^* W_{[i,n]} .
\]
The equality follows by telescoping, and the effects increase and are
bounded by $I$. This describes a search that stops at its first success.

\subsection{The distribution of the first nonzero record}

Say that a cut \emph{excludes} a pair $i<j$ if it reads both records and
gives probability zero to $a_i=a_j=1$, with every other outcome summed
out. It suffices to consider the part of the cut through $j$. A zero
obtained by postselecting other outcomes does not meet this condition.

\begin{theorem}[Pairwise exclusion]\label{main}
Suppose that for each $i<j$ some cut excludes the pair. Put
$p_i=\mu_{\{i\}}(1)$. Then $\sum_i p_i\leq 1$, and for every finite cut $F$,
\begin{equation}\label{glue}
 \mu_F(x)=
 \begin{cases}
  1-\sum_{k\in F}p_k & \text{if }x=0,\\
  p_i & \text{if }x_i=1\text{ and }x_k=0\text{ for }k\in F\setminus\{i\},\\
  0 & \text{if }x\text{ contains at least two ones}.
 \end{cases}
\end{equation}
There is a unique probability law on $\{0,1\}^{\N}$ with these marginals.
In particular, $e_i=1-\sum_{j\geq i}p_j\to 1$.
\end{theorem}

\begin{proof}
Fix $i<j$ and a witnessing cut through $j$. In \eqref{history} the sum
of the squared norms over all branches with the prescribed ones is zero.
Every one of these vectors is therefore zero. Sum the vectors, leaving
the factors in their original order. Each extra read at $k$ contributes
$P_k+Q_k=I$. Thus
\begin{equation}\label{zero}
 P_jP_i\psi=0 \qquad(i<j).
\end{equation}
The same sum of vectors would give the branch with all extra reads omitted
even if some terms were nonzero. In that case its squared norm could
differ from the sum of their squared norms.

Set $v_i=P_i\psi$. For $j>i$, \eqref{zero} puts $v_i$ in $\ker P_j$
and $v_j$ belongs to $\operatorname{ran}P_j$. The $v_i$ are consequently
orthogonal. More precisely, if the reads so far form a set $D$ and all
have given zero, the branch vector is
\begin{equation}\label{residual}
 W_D\psi=\psi-\sum_{k\in D}v_k .
\end{equation}
This holds initially. At the next read $j$, applying $P_j$ to the right
side gives $v_j$, so applying $Q_j$ subtracts $v_j$. Once a one occurs
at $i$, the branch is $v_i$. Each later $Q_j$ fixes this vector and each
later $P_j$ kills it.

Taking squared norms gives \eqref{glue}, since
$\ip{\psi}{v_i}=\norm{v_i}^2=p_i$. Nonnegativity on every prefix gives
the series bound. Assign mass $p_i$ to the sequence with its sole one at
$i$ and mass $1-\sum_i p_i$ to the zero sequence. These masses are forced,
since the event of two or more ones is a countable union of null events.
Equation~\eqref{tail} gives the stated suffix probabilities.
\end{proof}

The forward implication of \eqref{Y} can be tested separately for each
pair, or in the cut reading the entire suffix beginning at $i$. In the
latter case that suffix excludes every pair with first index $i$.
Either interpretation gives the hypothesis of Theorem~\ref{main}.
The reverse implication requires $e_i=0$ for every $i$, which is impossible.

Under pairwise exclusion the error $d_i$ of the whole equation in its
suffix is just $e_i$. Thus
\[
 d_{i+1}-d_i=p_i,\qquad \lim_{i\to\infty}d_i=1.
\]
Conversely, let $(d_i)$ be any nondecreasing sequence in $[0,1]$ tending
to one. Give mass $d_1$ to the zero sequence and mass $d_{i+1}-d_i$ to
the sequence with its only one at $i$. The masses sum to one. On the
$L^2$ space of this law, take $\psi=1$ and let $P_i$ multiply by the
$i$th coordinate. These projections realize the prescribed errors with
pairwise exclusion.

\subsection{A deletion rule and the role of causality}

The finite argument of Nurgalieva and Vilasini
\cite[Thm.~2 and \S9.1, Eq.~(34)]{NV} uses the first forward implication
as a single inference involving all $n$ outcomes. Their reasoning rule
then requires joint compatibility. Their finite equations range over
$i<n$, whereas our opening truncation also imposes the empty conjunction
at $n$. Neither truncation inherits a finite deadline for a witness from
the infinite reverse implication.

If the law of every full prefix already reproduces every cut inside it
by marginalization, consistency under deletion of the final read gives
a common law immediately. Theorem~\ref{main} assumes no such compatibility.
Its pair witnesses may come from different cuts. What replaces the
compatibility hypothesis is a property of zero probabilities.

Suppose finite binary laws are consistent under deletion of the last read.
Fix the outcomes at all sites of a cut except one. Let $b_0,b_1$ be the
probabilities of the two completions and $u$ the probability of the fixed
outcomes with that site omitted. Consider the rule
\begin{equation}\label{local}
 b_a=0\quad\Longrightarrow\quad u=b_{1-a}\qquad (a=0,1).
\end{equation}
In \eqref{history} the omitted branch is the sum of the two branches, so
the rule holds. When both completions occur, this instance of the rule
gives no information about $u$. In the circuit the triangle inequalities
still give $|\sqrt{b_0}-\sqrt{b_1}|\leq\sqrt u\leq\sqrt{b_0}+\sqrt{b_1}$.

\begin{proposition}\label{deletion}
Under \eqref{local}, pairwise exclusion as in Theorem~\ref{main} implies
\eqref{glue}.
\end{proposition}
\begin{proof}
If both completions have probability zero, we can delete the site.
Repeating this in each witnessing cut gives
$\mu_{\{i,j\}}(1,1)=0$. We show that every pattern with at least two
ones has probability zero by induction on the size of the cut and,
for a fixed size, on the number of zeros. The all-one pattern is
excluded by its first pair and consistency under deletion of final reads.
Otherwise choose a zero. Deleting it gives a null pattern by the first
induction, and changing it to one gives a null pattern by the second.
Rule~\eqref{local} forces the original pattern to be null as well.

In a pattern with exactly one nonzero entry, changing any zero to one is
now impossible. Hence deletion of each zero preserves the probability.
The singleton law gives $p_i$ and normalization gives the remaining mass.
\end{proof}

There is also a direct support criterion. Suppose the marginals at each
site agree across cuts, and any possible finite outcome can be extended
to an assignment possible on any prescribed finite list of cuts. A
pattern with two ones could never extend to the cut that excludes that
pair. Hence only the patterns in the first two lines of \eqref{glue}
remain, and the singleton marginals determine their probabilities.
The argument still works if exclusion of each pair follows jointly
from finitely many support constraints.

Causality and agreement of singleton marginals alone allow a different
behavior. Consider a register initially in state $*$, which is unchanged
by omission. A read in state $*$ outputs a fair bit $b$ and sets the
state to $1-b$. In a binary state a read simply reports that state.
Every nonempty cut thus begins
\[
 b,\ 1-b,\ 1-b,\ \ldots
\]
up to its length. Every suffix satisfies its own first equation in
\eqref{Y}, and every two-site cut excludes $(1,1)$. Yet in a triple the
last two outputs agree. Fix both to one and vary the first read. Then
$u=b_1=0$ and $b_0=1/2$, violating \eqref{local}. Here changing the
setting changes the update itself. The example isolates the limits of
terminal consistency and agreement of singleton laws. It supplies no
joint compatibility or trust assumptions of the kind used in \cite{NV}.

\section{The possible errors in the Yablo chain}\label{quant}

We now drop all pair exclusions. Test the entire $i$th equation in
the suffix beginning at $i$ and let $d_i$ be its failure probability.
There are two disjoint ways to fail. Either the entire suffix is zero,
or the first record is one and some later record is also one. Write
\begin{equation}\label{viol}
 d_i=e_i+f_i,\qquad
 f_i=\mu_{[i,\infty)}(a_i=1,\ a_j=1\text{ for some }j>i).
\end{equation}
Each $d_i$ belongs to its own experiment. With a common law we could
count failures on each sequence. Infinitely many ones give a failure at
each one. Finitely many ones leave a tail on which every equation fails.
In either case the count is infinite, so monotone convergence would give
$\sum_i d_i=\infty$. For different cuts the count need not be defined
on a common probability space. The same conclusion nevertheless holds.

\begin{theorem}[Error sequences]\label{rates}
A sequence $(\delta_i)_{i\geq 1}$ in $[0,1]$ is realized as $d_i=\delta_i$
for all $i$ by a circuit of the form \eqref{history} if and only if
\[
 \sum_{i=1}^{\infty}\delta_i=\infty .
\]
Whenever such a realization exists, one with independent commuting
records suffices. The circuit may grow with time, and its parameters
may depend on the prescribed sequence.
\end{theorem}

\subsection{Adjacent suffixes}

The difficulty in making both errors small is visible at the first step
of a search. Write $T_{i,n}=W_{[i+1,n]}$ for $n>i$, and retain
$v_i=P_i\psi$. The probability that the first record is one and all
remaining records through $n$ are zero is $\norm{T_{i,n}v_i}^2$.
Its limit is $p_i-f_i$. But this branch is the difference of two
all-zero branches,
\[
 T_{i,n}v_i=T_{i,n}\psi-T_{i,n}Q_i\psi .
\]
The two vectors on the right come from suffixes starting at $i+1$ and $i$.
Taking norms and passing to the limit gives
\begin{equation}\label{adj}
 \sqrt{p_i-f_i}\leq \sqrt{e_{i+1}}+\sqrt{e_i},
 \qquad p_i\leq f_i+2e_i+2e_{i+1}.
\end{equation}
If the errors were summable, the single-record probabilities would also
be summable. To see the consequence for a search, we need to estimate
the probability that the search ever succeeds.

\begin{lemma}\label{loss}
For a finite cut $F$ and vectors $u,\xi$ in the circuit Hilbert space,
\begin{equation}\label{tel}
 \big|\ip{u}{\xi-W_F\xi}\big|
 \leq \left(\sum_{j\in F}\norm{P_j u}^2\right)^{1/2}
       \left(\norm{\xi}^2-\norm{W_F\xi}^2\right)^{1/2}.
\end{equation}
In particular,
\begin{equation}\label{union}
 1-e(F)\leq 4\sum_{j\in F}p_j .
\end{equation}
\end{lemma}
\begin{proof}
For Gao's quantum union bound \eqref{union} \cite[Thm.~1]{Gao}, we
follow O'Donnell and Venkateswaran \cite[Thm.~1.3 of the preprint]{OV}
and keep the test vector $u$ free. Let $w_j$ be the vector immediately before $j$ along the
all-zero branch from $\xi$. The step at $j$ removes $P_jw_j$ and
reduces the squared norm by $\norm{P_jw_j}^2$. Hence
\[
 \ip{u}{\xi-W_F\xi}=\sum_{j\in F}\ip{P_j u}{P_jw_j},
 \qquad
 \sum_{j\in F}\norm{P_jw_j}^2=\norm{\xi}^2-\norm{W_F\xi}^2 .
\]
Cauchy--Schwarz gives \eqref{tel}. With $u=\xi=\psi$ the left side is
at least $1-\sqrt{e(F)}\geq (1-e(F))/2$. If $e(F)<1$, divide by
$\sqrt{1-e(F)}$ and square. For $e(F)=1$ the claim is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rates}]
If $\sum_i d_i<\infty$, then \eqref{adj} gives $\sum_i p_i<\infty$.
By \eqref{union} on $[i,n]$, followed by $n\to\infty$,
\[
 1-e_i\leq 4\sum_{j\geq i}p_j\longrightarrow 0 .
\]
This contradicts $e_i\leq d_i\to 0$.

Conversely, suppose $\sum_i\delta_i=\infty$. On the $L^2$ space of the
product of Bernoulli laws with means $\delta_i$, take the constant unit
vector and the coordinate projections. Equivalently, at step $i$ prepare
a fresh qubit in $\sqrt{1-\delta_i}\,|0\rangle+\sqrt{\delta_i}\,|1\rangle$
and use the computational basis. Every suffix contains a one almost surely, since
\[
 \prod_{j=i}^n(1-\delta_j)
 \leq \exp\left(-\sum_{j=i}^n\delta_j\right)\longrightarrow 0 .
\]
In particular, a one occurs strictly after $i$ almost surely. The $i$th
equation fails exactly when $a_i=1$, up to a null event. Thus $d_i=\delta_i$.
\end{proof}

\subsection{Constraints on two-record experiments}

For $i<j$, put $r_{ij}=\mu_{\{i,j\}}(1,1)=\norm{P_j v_i}^2$.

\begin{corollary}\label{twocuts}
For every $i<n$,
\begin{equation}\label{error}
 \sqrt{p_i}\leq \sqrt{e_{i,n}}+\sqrt{e_{i+1,n}}+
                 \left(\sum_{j=i+1}^n r_{ij}\right)^{1/2}.
\end{equation}
For $p_i>0$ put $S_i=\sum_{j>i}\mu_{\{i,j\}}(a_j=1\mid a_i=1)$.
Then
\begin{equation}\label{diverge}
 e_i=e_{i+1}=0\ \Longrightarrow\ S_i\geq 1,
 \qquad
 \liminf_{k\to\infty}e_k=0\ \Longrightarrow\ S_i=\infty .
\end{equation}
\end{corollary}
\begin{proof}
For \eqref{error} assume $p_i>0$ and take $u=\xi=v_i$ and $F=[i+1,n]$
in \eqref{tel}. Estimating the second factor by $\sqrt{p_i}$ gives
\[
 p_i\leq \sqrt{p_i}\,\norm{T_{i,n}v_i}
        +\sqrt{p_i}\left(\sum_{j=i+1}^n r_{ij}\right)^{1/2}.
\]
Divide by $\sqrt{p_i}$ and use the adjacent-suffix identity.
If $e_i=e_{i+1}=0$, letting $n\to\infty$ gives $\sum_{j>i}r_{ij}\geq p_i$.
For $p_i=0$, \eqref{error} is immediate.

Now keep $u=v_i$ but start the search from $\xi=\psi$ at any $k>i$.
Since $\ip{v_i}{\psi}=p_i$, \eqref{tel} gives
\begin{equation}\label{distant}
 p_i\leq \sqrt{p_i e_{k,n}}+
          \left((1-e_{k,n})\sum_{j=k}^n r_{ij}\right)^{1/2}.
\end{equation}
Since $i$ is read first in each pair, $S_i=p_i^{-1}\sum_{j>i}r_{ij}$.
If $S_i<\infty$, let $n\to\infty$ in \eqref{distant}. The second term
is then bounded by the square root of a tail of a convergent series.
Taking the lower limit as $k\to\infty$ gives
\[
 p_i\leq\sqrt{p_i\liminf_{k\to\infty} e_k},
 \qquad\text{hence}\qquad \liminf_{k\to\infty}e_k\geq p_i>0 .
\]
This proves the second assertion of \eqref{diverge}.
\end{proof}

The bound $S_i\geq1$ in the first assertion is sharp. Take a deterministic
sequence whose only ones occur at $i$ and $i+1$. Both indicated suffixes
contain a one, and only the pair $(i,i+1)$ contributes to $S_i$.

\section{Reference graphs}\label{graphs}

Let $D$ be a graph on $\N$ in which every edge points to a later index.
Write $N(i)$ for the set of out-neighbors of $i$ and $C_i=\{i\}\cup N(i)$.
The row at $i$ is the equation
\begin{equation}\label{nor}
 a_i=1\quad\Longleftrightarrow\quad
 a_j=0\ \text{for every }j\in N(i).
\end{equation}
In Boolean notation, $a_i$ is the NOR of its successors, with the empty
NOR equal to one. This is the graph form of a conjunction of falsity
assertions \cite{Cook}. The set of vertices assigned one by a solution is
a \emph{kernel} of $D$. It contains no adjacent vertices and every vertex
outside it has an edge into it. Conversely, the indicator of a kernel
solves all the rows \cite{DW}.

We test row $i$ in the cut $C_i$. Its reverse implication fails with
probability $e(C_i)$. Its forward implication is certain if and only if
each edge $i\to j$ is excluded in some cut, possibly depending on the
edge. Indeed, certainty makes $C_i$ itself a witness for each edge.
Conversely, exclusion gives $P_jv_i=0$ for every $j\in N(i)$ by the
argument for \eqref{zero}. After a one at $i$, every ensuing zero in this
cut leaves $v_i$ unchanged. A first one among the successors therefore has
probability zero at every finite index, and the union is countable.

\subsection{Transitivity and sinks}

For the full chain the cut starting at $i+1$ is contained in the set
of successors of $i$. The next bound isolates the effect of this inclusion.

\begin{lemma}\label{nest}
Suppose the edges from $i$ are excluded. If $C\subseteq N(i)$, then
$e(C)\geq p_i$.
\end{lemma}
\begin{proof}
For every finite $F\subseteq C$, each $Q_k$ with $k\in F$ fixes $v_i$.
Moving the factors across the inner product gives
\[
 p_i=\ip{W_F^*v_i}{\psi}
    =\ip{v_i}{W_F\psi}\leq \sqrt{p_i\,e(F)} .
\]
This proves the claim for $p_i>0$ by taking initial segments of $C$, and
the claim is immediate for $p_i=0$.
\end{proof}

A sink is a vertex without successors. A graph is transitive if
$i\to j$ and $j\to k$ imply $i\to k$. For a transitive relation without
sinks, the Boolean inconsistency is the one in Ketland's uniform Yablo
scheme \cite{Ketland}. The quantum constraint extends to graphs with
sinks and determines the outcomes in every cut.

\begin{theorem}[Transitive graphs]\label{trans}
For a transitive forward graph, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item Some circuit of the form \eqref{history} makes every row certain
       in its own cut.
 \item The graph has a kernel.
 \item Every nonsink has an edge to a sink.
\end{enumerate}
The sinks then form the unique kernel. In every realization, each cut
gives the restriction of the sink indicator with probability one.
\end{theorem}
\begin{proof}
Assume \textup{(i)}. For any edge $i\to j$, transitivity gives
$C_j\subseteq N(i)$. Hence $p_i\leq e(C_j)=0$ by Lemma~\ref{nest}.
At a sink $s$ the row requires $p_s=1$. Each projection therefore kills
or fixes $\psi$ according as its vertex is a nonsink or a sink.
Formula~\eqref{history} gives the deterministic restriction of the sink
indicator on every finite cut and hence on every infinite cut. This
indicator solves all rows, proving \textup{(ii)}.

Every kernel contains the sinks. If a kernel contained a nonsink $i$,
take an edge $i\to j$. Then $j$ lies outside the kernel and must point
to a member $k$ of it. Transitivity gives $i\to k$, contradicting
independence. Thus the kernel consists exactly of the sinks, giving
\textup{(iii)}. Under \textup{(iii)}, writing the sink indicator into the
memories realizes \textup{(i)}.
\end{proof}

The obstruction on a transitive graph without sinks also applies to a
collective test for the presence of a one. In a common Hilbert space put
$H_j=\bigcap_{k\in C_j}\ker P_k$. Suppose the edge exclusions hold and
a success effect $0\leq E_j\leq I$ vanishes on $H_j$. Then
$I-E_j\geq\operatorname{proj}_{H_j}$. For $i\to j$ we have $v_i\in H_j$,
so the failure probability is at least
$\norm{\operatorname{proj}_{H_j}\psi}^2\geq p_i$. If every test succeeded
with certainty, all $p_i$ would vanish and $\psi$ would itself lie in
every $H_j$. This argument includes the test projecting onto the closed
span of the ranges of the $P_k$ in the row.

\subsection{Finite support and finite probability constraints}\label{supports}

For the remainder of the paper each row consists of commuting projections
on a common Hilbert space. Different rows may contain incompatible tests.
If $F\subseteq C_i$ is finite, then $\mu_F$ is the marginal of $\mu_{C_i}$
on $F$. Indeed, in a row prefix containing $F$, commutativity lets us
sum out each unwanted factor using $P_j+Q_j=I$ in the joint projection.

A valuation is a sequence $x\in\{0,1\}^{\N}$. It respects the
\emph{finite commuting supports} if $\mu_F(x|_F)>0$ for every finite set
$F$ of pairwise commuting records. We use only the specified binary records
as variables. No values are required for additional observables.

For a commuting row, a valuation respecting these supports already
obeys the forward implication whenever the row is certain. A violation
would be visible on a pair. For the reverse implication a violation may
require inspecting the whole row. Two elementary compactness observations
locate the difference.

\begin{proposition}\label{compact}
Suppose each row is commuting and certain, and the graph has no kernel.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item Some finite collection of finite subsets of rows has no common
       probability law for the corresponding cut distributions.
 \item If each row law is concentrated on finitely many patterns, some
       finite collection of finite commuting cuts has no common supported
       valuation. This hypothesis holds in finite dimension.
\end{enumerate}
\end{proposition}
\begin{proof}
For \textup{(i)}, suppose every finite collection of finite subsets of
rows admitted a common law.
Extend each such law to the full product by fixing all unused bits to
zero. The probability measures on the compact metrizable space
$\{0,1\}^{\N}$ are weakly compact. Prescribing the probabilities of
cylinders is a closed condition, since their indicators are continuous.
The finite intersection property gives a measure matching every finite
restriction of every row. Its marginal on each $C_i$ equals $\mu_{C_i}$ by agreement
on all finite initial segments. The countable intersection of the row
events then has measure one, although a point in it would give a kernel.

For \textup{(ii)}, fix a row. From each of its positive-mass patterns
having $a_i=0$ choose one successor with value one. There are only
finitely many chosen sites. The support on these sites together with $i$
forces the reverse implication. The pair supports force the forward
implication as above. Thus a valuation respecting all finite commuting
supports would give a kernel. Each finite support condition is closed
in the product, so compactness gives a finite obstruction. In finite
dimension a commuting family has a common eigenbasis, and each basis
vector gives only one row pattern. Here finite dimension refers to one
space for the whole row. A separate finite dimension for each prefix
gives no such bound.
\end{proof}

The first assertion requires no bound on dimension. To separate it from
the second, we will arrange that a witness occurs almost surely in a row
but can escape any finite set of tests.

\section{An acyclic quantum realization without a kernel}\label{construction}

\begin{theorem}\label{example}
There is a forward graph on $\N$ with a fixed circuit satisfying the
following conditions. The binary projections are distinct and both
outcomes of every record have positive probability.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
 \item Each row is commuting and certain in its own cut. The graph has
       no kernel.
 \item Every positive-probability outcome on a finite commuting cut extends
       to a valuation $x$ such that $\mu_F(x|_F)>0$ for \emph{every} finite
       cut $F$, including noncommuting cuts.
 \item For every finite list of rows there is a valuation possible on every
       finite cut whose restriction to each listed row has positive
       probability as a complete infinite pattern.
 \item Six triples on nine records, each triple commuting, have no common
       probability law. There is also a finite probability obstruction
       using only subsets of the prescribed rows.
\end{enumerate}
\end{theorem}

The choices in \textup{(ii)} and \textup{(iii)} are separate. In fact, a
single prescribed outcome in \textup{(ii)} can prevent the conclusion of
\textup{(iii)}. We prove this in Section~\ref{extension}.

Part \textup{(ii)} also limits what one can infer from a finite
observation. Every implication forced by a finite commuting support
holds in the extending valuation. Starting from the given outcome, a
chain of such implications cannot force its negation.

The construction uses three features of a countable family. First, a
finite contradiction can be repeated in countably many copies, so that
a finite list of rows leaves a copy unused. Second, an event can be
covered by countably many proper subevents in such a way that every
finite subfamily misses a set of positive probability. Third, each
point of the event can belong to arbitrarily late subevents. We use
the last two features together to replace a graph with cycles by one
in which all references point forward.

\subsection{A finite system of orthogonal partitions}\label{core}

We first construct a finite directed graph with vertex set $V$,
out-neighbor sets $D(v)$ and nonzero projections $R_v$ on two qubits.
For every $v$ the projections indexed by $\{v\}\cup D(v)$ will form
an orthogonal partition of the identity. Thus exactly one member of
that row gives one in a joint measurement. At the same time the Boolean
NOR equations will have no simultaneous solution.

Use the Peres--Mermin square \cite[Eq.~(26) of the preprint]{PM}, with
$X,Y,Z$ the Pauli matrices and juxtaposition denoting tensor product,
\begin{equation}\label{square}
 \begin{array}{ccc}
    XI & IX & XX\\
    IZ & ZI & ZZ\\
    XZ & ZX & YY
 \end{array}
\end{equation}
Each line $\ell$ (row or column) consists of commuting observables
$A_1,A_2,A_3$ with $A_1A_2A_3=\epsilon_\ell I$. The sign is positive
except in the last column. For instance, $(XZ)(ZX)=YY$ whereas
$(XX)(ZZ)=-YY$. A choice of signs for the nine entries would give product
$+1$ over the six lines, since each entry occurs twice. The required
product is $-1$.

To express the sign constraints using NOR alone, introduce two vertices
$A^+,A^-$ for each entry $A$. They point to one another and carry
$R_{A^s}=(I+sA)/2$ for $s=\pm1$. Their equations choose exactly one sign.
Fix a line and one of the four forbidden words
$b=(b_1,b_2,b_3)$ with $b_1b_2b_3=-\epsilon_\ell$. Let $L_i$ be the
literal $A_i^{-b_i}$, true when the chosen sign differs from $b_i$.
Add three new vertices with equations and projections
\begin{equation}\label{triangle}
 z_i=\neg(z_{i+1}\lor L_i),\qquad
 R_{z_i}=(I-R_{L_i})R_{L_{i+1}},\qquad i\pmod 3 .
\end{equation}
Thus $D(z_i)=\{z_{i+1},L_i\}$. If the signs equal $b$, the three
equations reduce to an odd cycle of negations. This excludes $b$.
Doing this for every forbidden word on every line leaves no Boolean
solution.

For the projection calculation, the actual signs must differ from $b$
in an odd number of places. The joint eigenspaces and the corresponding
values of the three new projections are therefore described by
\[
\begin{array}{c|cccc}
 (L_1,L_2,L_3) &100&010&001&111\\ \hline
 (z_1,z_2,z_3)&001&100&010&000
\end{array}
\]
In each column exactly one of $z_i,z_{i+1},L_i$ is true, for each $i$.
All four sectors occur. Indeed, the joint projection
$(I+sA_1)(I+tA_2)/4$ has trace one for either choice of $s,t$, since
$A_1,A_2,A_1A_2$ are traceless. The third sign is fixed by their product.
This proves the partition property and nonvanishing for all
$18+6\cdot4\cdot3=90$ vertices. Some of the projections can coincide
between rows. We will distinguish their occurrences in the circuit.

\subsection{Selecting a copy}\label{copies}

Prepare the two qubits in the maximally mixed state $I/4$. Independently
let $M$ take value $n\in\N$ with probability $2^{-n}$ and put
$G_n=\ind_{\{M=n\}}$. We view indicators as multiplication projections
and suppress tensor identities. Introduce a selector $s_n$ and a copy
$(n,v)$ of every finite vertex for each $n$. Call these new vertices
\emph{types}. Their projections $B_b$ and out-neighbors $D_B(b)$ are
\begin{equation}\label{types}
\begin{array}{c|c|l}
 b & B_b & D_B(b)\\ \hline
 s_n & G_n & \{s_m:m\ne n\}\\[2pt]
 (n,v)& G_n R_v & \{s_m:m\ne n\}\ \cup\
                           \{(n,w):w\in D(v)\}.
\end{array}
\end{equation}
For any type $b$, the projections in its row are again an orthogonal
partition of the identity, now with the sum taken strongly. In a row
rooted at $(n,v)$, the selectors cover $M\ne n$ and the finite partition
covers $M=n$.

In a Boolean solution at most one selector could be true. If all were
false, the equation at each selector would force it to be true. The
unique true selector $s_n$ would leave the equations in copy $n$ exactly
as in Section~\ref{core}. Hence the type graph has no kernel.

\subsection{Distinct records and forward edges}\label{lift}

Simply repeating the same test at later times would leave its finite
support constraints intact. Instead, attach to each type $b$ a register
$K_b$ independent of all the others, of $M$ and of the qubits, with
\[
 \Pr(K_b=k)=3\cdot 4^{-k},\qquad k\in\N .
\]
Full support and independence suffice for the extension arguments.
The decay of the tail will enter the probability bounds.

The actual vertices are pairs $x=(b,F)$ with $F$ a two-element subset of
$\N$. Enumerate them once each in a sequence. For example, number the
types and order the vertices by the sum of the type number and the two
elements of $F$, breaking ties lexicographically. The record at $x$ tests
\begin{equation}\label{tag}
 P_x=B_b\,\ind_{\{K_b\in F\}} .
\end{equation}
For $x=(b,F)$ and a later vertex $y=(c,H)$, draw the edge $x\to y$
precisely when
\begin{equation}\label{arcs}
 c\in D_B(b)\qquad\text{or}\qquad
 \big(c=b\ \text{and}\ H\cap F=\varnothing\big).
\end{equation}
Every test has probability strictly between zero and one. Two tests
of the same type differ on a register value in the symmetric difference
of their pairs. For different types, we can set the first register inside
its pair and the second outside its pair while retaining positive weight
for the first type. Thus all projections are distinct.

Fix $x=(b,F)$. Its row commutes by \eqref{types} and \eqref{tag}.
In the type partition at $b$, exactly one type $c$ is active, meaning
that its projection gives one. If $c\ne b$, the root gives zero, and
infinitely many later pairs of type $c$ contain $K_c$. All of them are
successors giving one. If $c=b$ and $K_b\in F$, the root gives one and
every successor gives zero. Finally, if $c=b$ and $K_b\notin F$, we can
pair $K_b$ with any integer outside $F\cup\{K_b\}$. Infinitely many of
these pairs occur later and give a successor with value one.
This proves certainty. It also shows that each row law is atomic, since
its full pattern is determined by $c$ and $K_c$.

To recover a contradiction from the forward graph, we must still exclude
a Boolean assignment that uses a type only at early times. Call a value
one a \emph{hit}. A hit at $(b,F)$ forbids all later hits of types in
$D_B(b)$. Beyond any given later time, choose a vertex $(b,H)$ with
$H\cap F=\varnothing$. It is a successor of $(b,F)$, so its value is
zero. Its own equation requires a still later hit. The only remaining
possibility is a hit of type $b$. Thus one hit of a type forces hits of
that type arbitrarily late.

Mark every type that has a hit. If $c\in D_B(b)$ and $b$ is marked,
then $c$ cannot be marked, since otherwise it would have a hit later
than a hit of $b$. If $b$ is unmarked, any of its vertices needs a
witness from a type in $D_B(b)$. The marked types would form a kernel of
the type graph, which is impossible. This proves Theorem~\ref{example}
\textup{(i)} at the level of the projections. The passage to later
occurrences is related to the logical unwinding of sentences
\cite[\S6.1]{DeRosa}. Here the disjoint pairs in \eqref{arcs} force the
recurrence even though the repeated tests are distinct.

\subsection{Implementation by a single circuit}\label{circuit}

Represent the register projections on $L^2(\Omega,\nu)$, where $\nu$ is
the product law of $M$ and the $K_b$, with the constant unit vector $1$.
To implement their tests with qubits, give each register an independent
stream of qubits prepared in $|+\rangle$. For $M$, take the position of the first one in the
computational basis. For each $K_b$, group its stream into consecutive
two-bit blocks and take the position of the first block different from
$00$. The probability of a first such block at $k$ is
$(1/4)^{k-1}(3/4)$. A stream with no such block has measure zero.
Testing a specified value requires only a finite prefix of the stream.
All register tests are diagonal in this basis, so this construction
reproduces the product law for every finite circuit experiment. Each
finite stage uses only finitely many qubits. For a common space one
can take the infinite tensor product relative to the prepared vectors,
that is, the completion of the span of tensors with finitely many
factors changed.

Write $P_i$ for the test at the $i$th vertex. Give each step a fresh
memory qubit $L_i$ in state $|0\rangle$ and let $X_{L_i}$ flip it. Set
\[
 V_i=Q_i\otimes I_{L_i}+P_i\otimes X_{L_i},\qquad
 U_i=V_i V_{i-1}^*,\qquad V_0=I .
\]
After $U_i$, either read $L_i$ in the computational basis or leave it
coherent. The next operation begins by undoing $V_i$ in both cases.
With no readouts, $U_i\cdots U_1=V_i$. On a branch where $L_i$ has been
read, undoing $V_i$ resets the memory and leaves $P_i$ or $Q_i$ acting
on the system. This gives \eqref{history} on the prepared input.

On the full space, pulling the pointer projection back through the
unread circuit gives
\[
 \widehat P_i=P_i\otimes |0\rangle\langle0|_{L_i}
             +Q_i\otimes |1\rangle\langle1|_{L_i}.
\]
For $i\ne j$ we have
$[\widehat P_i,\widehat P_j]=[P_i,P_j]\otimes Z_{L_i}Z_{L_j}$,
where $Z_{L_i}$ is Pauli $Z$ on $L_i$.
Thus the commuting families are exactly the same before and after
adjoining the memories. For each finite commuting family the products of
the pulled-back projections and their complements form a joint sharp
measurement giving the cut probabilities for every input. This checks
compatibility in the sense of \cite[Def.~11]{NV} without restricting that
check to the ready state of the memories. Orthogonality is a separate
matter. Even if $P_iP_j=0$, the product $\widehat P_i\widehat P_j$
restricts to $P_iQ_j=P_i$ when $(L_i,L_j)=(0,1)$. All orthogonality
arguments below concern the system projections, equivalently the
restrictions of the pulled-back projections to the ready subspace.

One can also use the correlated system and memory readout of
\cite[Eqs.~(8)--(9) of the preprint]{VW}. Write the result of $P_i$
coherently into a fresh work qubit, then copy that qubit to $L_i$ by a
controlled flip. With both qubits initially zero, a system vector $w$
becomes
\[
 Q_iw\otimes|00\rangle+P_iw\otimes|11\rangle .
\]
On this subspace reading the correlated pair gives exactly the pointer
branches. Undoing both flips in reverse order resets both qubits.
No measurement within a degenerate eigenspace of $P_i$ is needed.

\section{Possible outcomes and their probabilities}\label{final}

\subsection{Extending an outcome and satisfying a list of rows}\label{extension}

Fix a finite commuting cut $C$ and an outcome $a$ of positive probability.
Choose values of $M$ and of the finitely many $K_b$ used in $C$ for
which $a$ still has positive conditional probability. This is possible
because these registers have countable ranges. Call a type $b$ selected
if $a$ contains a hit of that type, and for a selected type keep the
chosen value $k_b$ of its register. Define a valuation on all vertices by
\begin{equation}\label{valuation}
 x_{(b,F)}=1\quad\Longleftrightarrow\quad
 b\text{ is selected and }k_b\in F .
\end{equation}

In the chosen sector of the registers, every hit of type $b$ in $C$
requires $B_b$ to give one. With the registers fixed, the simultaneous
eigenspace for $a$ is a nonzero subspace of the two-qubit space.
It lies in the ranges of all the selected $B_b$ evaluated at the chosen
value of $M$. On this space
every test of a selected type reads only its register. This proves
$x|_C=a$.

Consider any other finite cut $F'$ in chronological order. Retain the
chosen value of $M$ and the selected register values. For each unselected
type in $F'$ choose a register value outside the union of its finitely
many tested pairs. These joint register conditions have positive
probability. Now each prescribed zero in $F'$ has zero-outcome projection
equal to the identity on this sector. Each prescribed one asks for a
selected $B_b$. The corresponding product fixes every vector in the
common subspace just found, regardless of the order of the factors.
The two-qubit state $I/4$ gives that subspace positive weight. The same
argument with the full two-qubit space applies if no type was selected.
Hence $\mu_{F'}(x|_{F'})>0$, proving \textup{(ii)}. The unselected
register values may depend on $F'$. The valuation \eqref{valuation}
is fixed throughout.

Commutativity of the initial cut matters. In copy one take, in order,
records of types associated with $(XI)^+,(ZI)^+,(XI)^-$. Each type
occurs arbitrarily late, so we can choose pairs in this order. Given
$M=1$ and all three registers in their respective pairs, three hits have
probability $(1/2)^3$ by successive measurements of $X,Z,X$ on the first
qubit. Yet the first and last records alone exclude two hits. This
three-hit outcome has no extension even to the two-record support.

For \textup{(iii)}, call $n$ the copy index of both $s_n$ and $(n,v)$.
Choose $N$ outside the copy indices of the listed roots. Give value one
precisely to the vertices $(s_N,F)$ with $1\in F$. On the event
\[
 M=N,\qquad K_{s_N}=1 ,
\]
of probability $2^{-N}\cdot 3/4$, every listed row has exactly this
pattern. Indeed, it contains no type $(N,v)$, and all selectors other
than $s_N$ vanish. The preceding register argument gives positive
probability on every finite cut by choosing the other registers anew
for that cut. The argument works for any family of roots omitting one
copy index.

The two extension statements cannot in general be combined. Prescribe
a hit at $(s_1,\{1,2\})$, an event of probability $15/32$, and list one
row rooted at $((1,v),\{1,2\})$ for each $v\in V$. In a valuation
respecting the finite commuting supports, the prescribed hit excludes
every selector of another copy. Mark $v$ if any record of type $(1,v)$
is a hit. Adjacent vertices of the finite graph have orthogonal
projections, so a two-record support forbids marking both. An unmarked
$v$ would need a marked neighbor to satisfy its listed row. Thus the marks
would form a kernel of the finite graph. Even the equations of these
listed rows are already incompatible with this prescribed outcome and
the finite supports.

\subsection{Two finite probability inequalities}\label{nine}

The first test uses six commuting cuts from the full circuit.
The second uses only finite portions of the rows of the graph.

\paragraph{Nine records.}
Return to the square \eqref{square}. For each entry
$A$, use just the record at $((1,A^-),\{1,2\})$. Denote its value by
$a(A)$ and report the sign $Y_A=1-2a(A)$. For each line $\ell$ let
$q_\ell$ be the probability in its three-record cut that
$\prod_{A\in\ell}Y_A\ne\epsilon_\ell$. Any common law of the nine records
would satisfy
\begin{equation}\label{classical}
 \sum_{\ell} q_\ell\geq 1,
\end{equation}
since each deterministic assignment violates at least one parity.
This is Cabello's inequality \cite[Eq.~(4) of the preprint]{Cabello}
written in terms of failure probabilities. The signed correlation for
line $\ell$ is $1-2q_\ell$, so the sum of the six signed correlations
is at most four under a common law.

Outside copy one, all nine reported signs are positive. Exactly one line
then fails. In copy one, a negative sign is missed precisely when its
register exceeds two, an event of probability
$\eta=1/16$ independent of the square. Each ideal sign is negative
with probability $1/2$. The union bound \emph{within each line} gives
\begin{equation}\label{witness}
 \sum_{\ell}q_\ell
 \leq \frac12+\frac12\cdot 6\cdot\frac{3\eta}{2}
 =\frac{25}{32}<1 .
\end{equation}
The weights $1/2$ here are the probabilities of $M\ne 1$ and $M=1$.
The inequality uses the unconditioned triple laws.

For the exact value, each allowed sign triple has probability $1/4$ in
copy one. On a positive line, three of the four triples have two negative
signs. Failure requires missing exactly one of them, so its conditional
probability is $3\eta(1-\eta)/2$. On the negative line the numbers of
negative signs are $1,1,1,3$. Missing an odd number adds $\eta^3$ to
the preceding expression. Thus
\[
 \sum_{\ell}q_\ell
 =\tfrac12\big(1+9\eta(1-\eta)+\eta^3\big)
 =\frac{6257}{8192}.
\]
These six triples need not be subsets of graph rows. In particular, two
negative signs in a line can occur together, whereas different types in
one graph row are orthogonal.

\paragraph{Finite subsets of the prescribed rows.}
For each $v\in V$ choose the row rooted at $((1,v),\{6,7\})$.
We will use the same five records of a type wherever that type appears
in the test. For the $90$ types $(1,v)$ and the seven selectors
$s_2,\ldots,s_8$, use the pairs
\[
 \{1,L\},\ \{2,L\},\ \{3,L\},\ \{4,L\},\ \{5,L\},
\]
where $L>7$ is large enough that all these records occur after all the
chosen roots. Such an $L$ exists since only finitely many vertices
precede the last root. Denote by $y_b$ the OR of the five bits of type
$b$. In the chosen row for $v$ we can read all the bits defining
\[
 y_{s_2},\ldots,y_{s_8},\qquad y_{(1,u)}\quad(u\in\{v\}\cup D(v)).
\]
Indeed, the five pairs avoid $\{6,7\}$, as required by \eqref{arcs}
for the root type. All other indicated types are its out-neighbors
in \eqref{types}. Since the row commutes, this finite cut gives the
corresponding marginal of the row.

Let $B$ be the event that all seven selector bits $y_{s_m}$ are zero.
Let $B_v$ be the event that all the indicated bits in the test for $v$
are zero, including the selectors. In any common law the vertices $u$
with $y_{(1,u)}=1$ form an independent set almost surely, by the
orthogonality on each edge. On $B$, if every $B_v$ failed, this set
would also meet every $\{v\}\cup D(v)$ and would be a kernel. Hence
such a law would require
\begin{equation}\label{rowbound}
 \Pr(B)\leq \sum_{v\in V}\Pr(B_v).
\end{equation}
In the circuit, the five records of one type share a single register.
Given that the type is active, all five miss with probability
\[
 h=\Pr(K_b\notin\{1,2,3,4,5,L\})=4^{-5}-3\cdot4^{-L}.
\]
If $2\leq M\leq8$, one of the seven selectors is active. For $M=1$,
one tested type in the finite partition is active. For $M>8$, all the
tested types vanish. Thus
\[
 \Pr(B)=\frac{129+127h}{256},\qquad
 \Pr(B_v)=\frac{1+255h}{256}.
\]
In particular,
\[
 \sum_{v\in V}\Pr(B_v)
 < 90\big(4^{-5}+2^{-8}\big)=\frac{225}{512}<\frac12\leq\Pr(B).
\]
This contradicts \eqref{rowbound} and proves Theorem~\ref{example}
\textup{(iv)}.

The accompanying \texttt{verify\_yablo.py} checks the finite partitions,
the triangle equations and the square parities by exact arithmetic. For
the second test it numbers the types in blocks of $91$, beginning each
block with its selector. With the ordering of Section~\ref{lift}, the
last root has ordering sum $91+6+7=104$, so $L=112$ suffices. For each
of the two tests the script computes the cut distributions, compares
their marginals on all pairwise overlaps and evaluates the inequality.

\subsection{The all-zero outcome}\label{last}

In each row of the construction, a finite set of tests can miss every
relevant register value. Every cylinder neighborhood of the zero
sequence therefore has positive probability. Yet in every row
\[
 \mu_{C_i}(0)=\lim_{n\to\infty}\mu_{C_i\cap[1,n]}(0)=0 .
\]
The zero valuation lies in every row's topological support and violates
every reverse implication.

Given a zero at the root, the event that some successor gives one has
probability one, but no fixed finite set of successors suffices. The contradiction in
Section~\ref{lift} uses this countable disjunction at arbitrarily late
vertices. Every finite list of rows still has the valuation of
Theorem~\ref{example}\textup{(iii)}.

There is a further distinction between the dependencies in \eqref{arcs}
and the reference relation defined by atomic inferences and trust in
\cite[\S5.1]{NV}. On an edge $i\to j$ the two compatible records exclude
two hits, and both singleton hit probabilities are positive. Consequently
the reverse inference $a_j=1\Rightarrow a_i=0$ is also certain. With
mutual trust, drawing both inferences as edges between agents would
already give a cycle. Acyclicity here belongs to the specified equations.
The absence of a Boolean solution gives no derivation of an observer's
contradiction under \cite[Axiom~1 and Defs.~12--13]{NV}.

For Yablo's original choice of successors, exclusion forces the opposite
limit. At each step of an unsuccessful search, \eqref{residual} subtracts
an orthogonal component of the input. Their squared norms sum to at most
one. The probability of finding a witness from $i$ onwards is their tail
sum $\sum_{j\geq i}p_j$, which tends to zero.

\end{document}